\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage{microtype}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\pdftrailerid{}\fi
\setlist{itemsep=2pt,topsep=4pt,parsep=1pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\1}{\mathbf 1}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}
\hypersetup{pdftitle={Gaussian limits under uniform mixing and time reversal},pdfauthor={Obinna Okechukwu},
 pdfsubject={Probability theory. Gaussian limits under uniform mixing and time reversal},pdfkeywords={time reversal, uniform mixing, Gaussian limits, stationary sequences}}
\title{Gaussian limits under uniform mixing and time reversal}
\author{Obinna Okechukwu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Does time symmetry rule out counterexamples to the central limit theorem under uniform mixing? A forward construction can influence the future by bounded functions of earlier observations, but controlling the reverse conditional probabilities requires a separate argument. We determine the moment and rate boundary for reversible processes. Let $h(k)$ decrease to zero and set $A(x)=\sum_{1\le j\le\log_2 x}h(2^j)/\sqrt j$. For centered strictly stationary sequences with diverging partial-sum variance, $\phi=O(h)$ and $\mathbb E X_0^2 L(|X_0|)<\infty$ force the standard Gaussian and Brownian limits precisely when $A$ is bounded or $\log L(x)/A(x)\to\infty$. The weight may be any finite nondecreasing function at least one. The converse holds even under time reversal and excludes every nondegenerate affine limit. The construction replaces causal corrections of the type in Adamczewski's announced example by averages over all translates of a window. Expanding a likelihood ratio across a cut gives a mixing estimate uniform in earlier rare observations.
\end{abstract}
\noindent\textbf{Keywords.} time reversal, uniform mixing, Gaussian limits, stationary sequences.

\smallskip
\noindent\textbf{2020 Mathematics Subject Classification.} Primary 60F05. Secondary 60G10, 60F17.

\section{Introduction}
If a uniformly mixing stationary process has the same law backwards and forwards, do its normalized sums have to converge to a Gaussian law? Reversibility requires equality of all finite-dimensional laws under $i\mapsto-i$. It forces the same bound on both directions of conditional mixing, including conditioning on arbitrarily rare events.

Let $h(k)$ be nonincreasing to zero, $L\ge1$ any finite nondecreasing function, and put
\[
 A(x)=\sum_{1\le j\le\log_2 x}\frac{h(2^j)}{\sqrt j}.
\]
Consider centered strictly stationary real sequences with $\E X_0^2 L(|X_0|)<\infty$ and $\sigma_n^2=\Var S_n\to\infty$, where $S_n=\sum_{i=1}^n X_i$. Write $\phi(k)$ for the supremum of $|\PP(F\mid E)-\PP(F)|$ over positive-probability past events $E$ through time zero and future events $F$ from time $k$ on.

\begin{theorem}[The reversible criterion]\label{rev}
Require the entire law to be invariant under time reversal. Among these sequences with $\phi=O(h)$ the standard central limit theorem at divisor $\sigma_n$ is guaranteed exactly when
\[
 \boxed{\quad A(\infty)<\infty\quad\text{or}\quad
          \log L(x)/A(x)\longrightarrow\infty .\quad}
\]
Use the second alternative only when $A$ diverges. The same statement holds for a simultaneous forward and backward bound, and for the Brownian invariance principle. If $A$ diverges and $R_*=\liminf_{x\to\infty}\log L(x)/A(x)<\infty$, there is an absolute $C$ such that for every $d>C R_*$ we can impose $\phi(k)\le d h(k)$ at every lag and still defeat \emph{all} nondegenerate full affine limits. In particular the threshold for the multiplicative constant is comparable to $R_*$ even under reversal. The argument does not identify the exact numerical multiplier.
\end{theorem}

In the Brownian conclusion the paths $S_{\lfloor nt\rfloor}/\sigma_n$ are taken in $D[0,1]$ with its $J_1$ topology. For $L=1$ the result distinguishes, for instance, the divergent rate $h(k)=(\log(e+k))^{-1/2}$ from every strictly larger log exponent. In this case the failure occurs under every prescribed positive multiplier.

\subsection{Why symmetry changes the construction}
The Ibragimov--Iosifescu problem \cite{il,io,pe90} concerns one-sided uniform mixing. Adamczewski's proposed counterexample \cite{ad} uses feedback from earlier observations. Rosenblatt's examples \cite[pp.~213--214]{ros}, described in \cite[p.~113]{br}, are stationary Markov chains that mix uniformly in just one direction. Averaging a process with an independent reversed copy introduces the original backward coefficient into the estimate. In particular such averaging does not by itself supply a reversible counterexample.

The forward estimates in \cite{ok-uniform-mixing,ok-uniform-moments} give the positive implication. We include the bound needed for it in Section~\ref{pos}. The main issue here is the converse. Every site receives the same contribution from a given window, so reflection permutes the windows and leaves the rule unchanged.

An old observation may contain an enormous rare mark. A bound obtained by differentiating every later update all the way back to that mark can be enormous too. Instead cut the line and expand the \emph{cost of the cut} once, to first order. Each first-order term uses just two normalized window sums. Disjoint spatial intervals give independence, and repeated truncation of the inner part of a window gives a geometric series. The higher-order terms already cost a sum of squares.

Time reversal of the law is different from the Markov property. A close comparison is Bradley's Theorem~3.3 \cite{br25}. For any positive envelope tending to zero more slowly than every exponential, he constructs a reversible stationary Markov chain with absolute regularity coefficients below that envelope and a nonnormal subsequential limit. Absolute regularity averages over the past. Here we must control the conditional probability on every past event, regardless of its probability. There is a second distinction. Berkes and Philipp \cite[Theorem~1]{bp} give partial attraction under a small first-lag coefficient and a marginal tail condition. In the unweighted example and in Section~8 we may take $\phi(1)<1/4$. The ratio $x^2\PP(|X_0|>x)/\E[X_0^2\1_{\{|X_0|\le x\}}]$ then tends to zero by finite variance or slow variation, respectively. These examples therefore admit Gaussian subsequences although no affine normalization works along the entire sequence. The processes constructed here retain information in a growing collection of windows. We make no assertion of a Markov representation that preserves the mixing bound.

\section{A forward estimate}\label{pos}
We give a short proof with absolute constants. It also explains the size of the correction that will be needed in the converse.

\begin{lemma}[Variance loss]
In the setting of Theorem~\ref{rev}, without reversibility or the weighted moment beyond square integrability, $\phi\le d h$ implies
\[
 \log(n/\sigma_n^2)\le C d A(n)+O_X(1)
\]
for an absolute $C$ (the additive constant may also depend on the envelope).
\end{lemma}

\begin{proof}
We compare a fixed amount of truncated variance at consecutive lengths. First we bound the effect of shortening a block, then we sum the costs of the doublings at which the variance falls.

\lead{The backward estimate} For $Z_l=S_l-S'_l$ with an independent copy, put $D_l(t)=1-|\E e^{it S_l}|^2$, $H_l(T)=\E\min((Z_l/T)^2,1)$. Choose $K$ so that the maximal correlation across $K$ is at most $1/16$, using $\rho\le2\sqrt\phi$ \cite{br}. If $l\ge K$, deletion of $K$ observations in the second half costs $b=K|t|\|X_0\|_2$ in the exponential's $L^2$ norm. The covariance of the original two exponentials is bounded by $\sqrt{D_l}((\sqrt{D_l}+b)/16+b)\le D_l/8+O_X(t^2)$. Hence
\[
 D_l\le q_0D_{2l}+O_X(t^2)\quad(D_{2l}\le1/4),\qquad q_0=2/3,
\]
since $(7/8)D_l\le1-\sqrt{1-D_{2l}}+O_X(t^2)$. If $H_N(T)\le1/16$, then $D_N(t)\le1/8$ on $|t|\le1/T$. For large $T$ iteration stays below $1/4$. Integrating at $t=u/T$, $0\le u\le1$, and using $1-\sin v/v\ge \min(v^2,1)/8$ gives
\[
 H_l(T)\le 16 q_0^s H_N(T)+O_X(T^{-2})\quad(N=2^s l).
\]
Moreover $H_{2^j}(2^{j/4})>1/16$ eventually. Otherwise iterate the bound for $D$ at $t=2^{-j/4}$ to any fixed dyadic length $l\ge K$ and divide by $t^2$. Since $\sqrt2 q_0<1$, this would bound all $\sigma_l^2$ by the same constant.

Let $u(z)=\min(|z|,R)$, $f_R=u^2-u^{12}/(6R^{10})$. Choose $T_j\ge2^{j/4}$ by solving $\E f_{j^{1/8}}(Z_{2^j}/T_j)=\delta=1/64$ by the intermediate value theorem. For independent symmetric copies $Y,Y'$ with $\E u(Y)^2$ bounded by an absolute constant,
\[
 \E f_R((Y+Y')/\sqrt2)\ge\E f_R(Y)+c R^{-10}\E u(Y)^{12}-C R^{-10}.
\]
Indeed the sum of the two signs minus $f_R(x)+f_R(y)$, multiplied by $R^{10}$, is bounded below by
$(u(x)^{12}+u(y)^{12})/8-C(u(x)^{10}u(y)^2+u(x)^2u(y)^{10})$.
Expand the polynomial inside the square (it is a global minorant). Outside, if the smaller magnitude is below $R/100$, the difference before multiplication exceeds $.14R^2$ by substitution. Otherwise the mixed term absorbs the range bound. Take expectations and absorb a small multiple of the pure powers.

\lead{The cost of a doubling} Only $c_j=\sqrt2T_j/T_{j+1}\ge1$ can increase $\log(2^j/T_j^2)$. At such a step put $T=T_{j+1}$, $R=j^{1/8}$ and $Y=\sqrt2 Z_{2^j}/T$. The backward estimate at $RT$ bounds $\E u(Y)^2$ absolutely, since $R^2 H_{2^{j+1}}(RT)\le2\delta$. Align both halves at zero and delete the first $2^{j-h_j}$ terms on the right, $h_j=\lceil12\log_2 j\rceil$. By the backward estimate at $T$ and the Lipschitz and range bounds, deletion costs $O(R^2j^{-3})$ in each expectation. Writing $e_j$ for the absolute change on making the shortened pair independent, we obtain
\[
 \E[f_R(Y)-f_R(Y/c_j)]+cR^{-10}\E u(Y)^{12}
 \le e_j+O(j^{-5/4}).
\]
The paired process has mixing bound $2\phi$ by the product inequality for total variation. In the absolute difference measure between joint and product laws the past marginal is bounded by $4\phi(2^{j-h_j})$ times its law, the future marginal by twice its law. This follows by conditioning, first on a countable generating algebra. The interaction $I(x,y)=f_R(x+y)-f_R(x)-f_R(y)$ satisfies $|I(x,y+z)-I(x,y)|\le C u(x)u(z)$ by the bounded second derivative away from the joins and continuous first derivative, then the Lipschitz and range bounds. For the shortened future the same capped second-moment bound follows by subadditivity of $u$ and the bound for the deleted prefix. Cauchy--Schwarz in the absolute difference measure now gives $e_j=O(\sqrt{\phi(2^{j-h_j})})=o(1)$. The first expectation on the left of the doubling inequality is nonnegative, since $f_R$ increases in the absolute value. Consequently $R^{-10}\E u(Y)^{12}=o(1)$. Since
$f_R(z)-f_R(z/c_j)\ge(1-c_j^{-2})(u(z)^2-R^{-10}u(z)^{12})$
and $\E u(Y)^2\ge\delta$, we have $(1-c_j^{-2})(\delta-o(1))\le e_j+O(j^{-5/4})$. In particular $c_j\to1$ along these steps, and $\log c_j^2\le C(e_j+O(j^{-5/4}))$.

\lead{Averaging the tests} In $J\le j<2J$, freeze the past half $x_j$ in units $T$. Telescope the interaction on the future intervals $(2^{j-r},2^j]$, $1\le r\le h_j$. With the sign giving $e_j$, center each increment under the future marginal. Its norm is at most $C a_j q_0^{r/2}$, $a_j=u(x_j)$, by the backward estimate on the added interval. Also $\E a_j^2\le C$. For fixed $r$ split indices modulo $r+1$, so intervals in a class are separated from one another and the past by at least $k=\lfloor 2^{J/2}\rfloor$.

For two tests at $i<j$ in a class their marginal covariance is bounded by $C a_i a_j q_0^{r/2}\theta^{j-i}$ with absolute $\theta<1$. To see this translate them jointly by $v2^{i+1}$, $0\le v<2^s$, $s=\lfloor(j-i)/2\rfloor$. The average of short translates has norm at most $(3/4)^{s/2}$ times the original by bisection and correlation below $1/2$. Each endpoint shift of the long test splits into at most one dyadic piece of each length $2^w$, $i+1\le w\le i+s$. The preceding cap estimate bounds its contribution by $C a_j(q_0^{(j-w)/2}+O_X(T^{-1}))$. Sum and apply Cauchy--Schwarz. Consequently every suffix has squared norm at most $W^2=C q_0^{r/2}\sum a_j^2$.

For fixed parameters write $D$ for the largest essential bound on the conditional mean of a suffix given the history through the previous test, starting with the past at zero. Stop any suffix on first crossing $D+8W$ in absolute value. Its total conditional mean at the crossing has magnitude at least $8W$, so conditional Jensen on disjoint crossings bounds their probability by $1/64$ (the case $W=0$ is immediate). Given the initial history this increases by at most $p=2\phi(k)$. Each test is bounded by $B=C J^{1/4}$. Comparing the stopped means by total variation and the two omitted means by $D$ times their crossing probabilities gives
$D\le2p(D+8W+B)+(2/64+p)D$.
Hence $D\le C p(W+B)$. Apply first at countably many dense parameters and extend the final bound by continuity. Averaging over the past and summing classes yields
\[
 \sum e_j\le Cp\sum_{r\le\lceil12\log_2(2J)\rceil}
 (\sqrt{(r+1)J}\,q_0^{r/4}+(r+1)J^{1/4})\le C'p\sqrt J .
\]
Only active steps are summed. Over dyadic $J$ each bound is paid for by the portion of $d A$ between indices $J/4$ and $J/2$. Telescope and use $2\sigma_{2^j}^2\ge\delta T_j^2$. For intermediate lengths keep the dyadic prefix and leave a fixed gap $K$ before the remainder. The correlation bound gives $\sigma_n\ge\sigma_{2^j}/2-K\|X_0\|_2$ for $2^j\le n<2^{j+1}$, proving the estimate.
\end{proof}

If $A$ stays bounded, Peligrad's linear lower bound criterion \cite{pe85} applies. Otherwise $A(n)=O_h(\sqrt{\log n})$ gives $\epsilon\sigma_n\ge n^{1/4}$ eventually for fixed $\epsilon>0$. Since $A(n)\le 5A(n^{1/4})$ eventually, $n/\sigma_n^2\le L(\epsilon\sigma_n)$ for large $n$ if $R_*>5Cd$. Thus the stationary Lindeberg expression is bounded by $\E X_0^2L(|X_0|)\1_{\{|X_0|>\epsilon\sigma_n\}}\to0$. This proves the positive assertions by \cite{pe85}.

\section{A signal that can be halved repeatedly}
Write $\|Z\|_{\exp}=\inf\{c>0:\E\exp(|Z|/c)\le2\}$. This is a norm by convexity. If independent centered $Z_i$ have these norms bounded by $b_i$, then
\[
 \Big\|\sum_i Z_i\Big\|_{\exp}\le C\left(\sum_i b_i^2\right)^{1/2}.
 \tag{1}
\]
Indeed $\E |Z_i|^p\le2p! b_i^p$ for integral $p\ge1$. Expansion and centering bound $\E e^{u Z_i}$ by $\exp(4u^2 b_i^2)$ for $|u|b_i\le1/2$. Multiply, use both signs at $|u|=(4\|b\|_2)^{-1}$, and reduce $|u|$ by another constant factor using Jensen. Also the $L^4$ norm is bounded by an absolute multiple of this norm.

A signal $x$ is an odd, shift-equivariant and reversal-equivariant function of i.i.d. site data with simultaneous sign symmetry. Its radius is the maximum distance to any input used at a site. Write $A_n(x)$ for a sum over $n$ consecutive sites and
\[
 v(x)=\lim_n \|A_n(x)\|_2/\sqrt n .
\]
For finite radius the square is the sum of the covariances by expansion. Thus a centered radius-$r$ error $\xi$ satisfies $v(\xi)\le\sqrt{4r+1}\|\xi_0\|_2$, since only the lags from $-2r$ to $2r$ enter. This is the reason for measuring errors of size $N^{-1/2}$ at radius $O(N)$. This gives a seminorm on jointly constructed signals. A finite average of translates differs from $x$ by a signal of seminorm zero.

Maintain $t>0$ and a power $m$ of 16 such that the radius is at most $m/4$ and
\[
 v(x)\le t,\qquad
 \sup_{r\le m}\|A_r(x)\|_{\exp}\le D t\sqrt m . \tag{2}
\]
Here $D$ is a large absolute constant fixed below. For some absolute $C_0$ independent of $D$, and $R=R(D)$,
\[
 \|A_r(x)\|_{\exp}\le C_0 t\sqrt r\qquad (r\ge Rm). \tag{3}
\]
Indeed sums on successive intervals of length $m$ are 1-dependent. The variance over $b$ such intervals is at most $(b+C D^2)mt^2$, since only the last adjacent covariance is missing in the long-run formula. Fix an integer $b\ge C D^2$. A block $Z$ of length $bm$ has variance at most $2bm t^2$ and $\|Z\|_{\exp}\le bDt\sqrt m$. For $|u|=1/(t\sqrt r)$, expansion yields
\[
 \E e^{\pm u Z}\le 1+bm/r+4(bD)^3(m/r)^{3/2}\le1+2bm/r
\]
once $R\ge16b^4D^6$ is sufficiently large. This choice ensures both the geometric-series bound $bD\sqrt{m/r}\le1/2$ and the displayed remainder estimate. Multiply over odd blocks, and separately over even blocks, which are independent within each class. This bounds each exponential norm by an absolute multiple of $t\sqrt r$. The remainder costs at most $bDt\sqrt m$. This proves (3). By blocking into intervals of length $m$ and using (1), the weaker bound $C D t\sqrt{m+r}$ holds at every length.

The constant $C_0$ is absolute even though the threshold $R$ depends on $D$. We can therefore choose the truncation functions before fixing $D$.

\subsection{One operation}
Fix $0<q\le1/64$. Take fresh i.i.d. standard Gaussians $g$ and let $G$ clip to $[-M,M]$. This permits arbitrary growth of $L$. For each window $W$ of $N$ consecutive sites define
\[
 P_W=\frac{\sum_{l\in W}x_l}{t\sqrt N},\qquad
 Q_W=\frac{\sum_{l\in W}g_l}{\sqrt N},\qquad
 V_N(g,x)_l=\frac1{N\sqrt N}\sum_{W\ni l} f(P_W,Q_W).
\]
Here $f(P,Q)=p(P)\chi(Q)$ is smooth with compact support, $p$ odd and $\chi$ even. Use a finite list of increasing lengths $N_i=16^i$, $N_{\min}\ge Rm$, with weights $a_i\ge0$ summing to one. At fixed $x$ compose the maps
\[
 T_i:g\mapsto g-(a_i/q)V_{N_i}(g,x),\qquad
 z=(T_{\rm first}\circ\cdots\circ T_{\rm last})(g),\qquad
 y=x+qtG(z).
 \tag{4}
\]
The largest window acts first. All operations commute with reversal and simultaneous sign change.

\begin{lemma}[One reduction]
The functions and the minimum window can be chosen so (2) holds for $y$ at $t/2$ and $m'=16N_{\max}$. The bound $B=\|f\|_\infty$ and $M$ can be absolute. Once $q$ is fixed, so are all derivative bounds, independently of the old field.
\end{lemma}

\begin{proof}
By (3) the fourth moments of $P_W$ are bounded by an absolute constant. Truncate the identity smoothly at a large absolute level with $|p(P)|\le|P|$, then dilate the even cutoff $0\le\chi\le1$ equal to one near zero. We can make $\sup_W\|f(P_W,Q_W)-P_W\|_2$ smaller than any fixed prescribed accuracy, and then make $J=\|\partial_Q f\|_\infty$ as small as desired with $B$ fixed. This uses independence and the standard Gaussian law of $Q_W$.

First take $G$ equal to the identity. Replacing $f$ by $P$ in $tV_N(g,x)$ gives an average of translates of $x$. The approximation error has radius at most $2N$ and one-site $L^2$ norm at most $t\sup_W\|f(P_W,Q_W)-P_W\|_2/\sqrt N$. Its seminorm is at most three times $t$ times the supremum. Choose this cost below $t/16$.

Telescope by adding maps at the inner end. Adding $T_r$ changes the input to $V_{N_i}$, $i<r$, by at most $e^{J/q} a_r B/(q\sqrt{N_r})$ pointwise, since each intervening map has Lipschitz constant $1+a_l J/q$ in supremum norm. The resulting change in $V_{N_i}$ is at most $J$ times this amount, is centered, and has radius below $3N_r$. Its seminorm is at most $4J e^{J/q}a_r B/q$. Sum with the weights $t a_i$. Take $J/q\le1$ sufficiently small that this costs below $t/16$. The translate averages cancel $x$ in $v$. The remaining Gaussian costs $qt$.

Restore $G$. Write $z^{[i]}$ for the result of using maps through index $i$, with $z^{[0]}=g$ before the first map and $i-1$ denoting the preceding list index. The increments in
\[
 qtG(z)=qtG(g)+\sum_i qt\big(G(z^{[i]})-G(z^{[i-1]})\big) \tag{5}
\]
have radius at most $3N_i$ and pointwise magnitude at most $eB t a_i/\sqrt{N_i}$. These locality and size bounds also hold when some windows are deleted. Indeed the added map moves a site by at most $a_iB/(q\sqrt{N_i})$, and the outer Lipschitz factors have product at most $e^{J/q}$. The total distance to an input is at most $\sum_{r\le i}N_r+m/4$. Only the deterministic bounds will be used for the deleted windows. In the unmodified list oddness gives the centering used in the seminorm and in (1). Take $N_{\min}$ so large that $B/(q\sqrt{N_{\min}})\le1$. Each intermediate value differs from $g_l$ by at most one. Thus the difference between each increment and its identity version vanishes unless $|g_l|>M-1$. The total seminorm cost of these differences is at most $8eBt\sqrt{\PP(|g_l|>M-1)}$, made smaller than $t/16$ by taking $M$ large. The base contribution changes by at most $2qt$ in seminorm. In particular $v(y)<t/2$.

For an increment in (5), split a sum of length $r$ into blocks of length $8N_i$ and a remainder. Odd blocks are independent, as are even blocks. Boundedness and (1) give a norm at most $C B t a_i\sqrt{r+N_i}$. Thus for $r\le m'$ the total update costs at most $C(1+B)t\sqrt{m'}$. By (3) the old signal costs at most $C_0t\sqrt{m'}$ for $r\ge Rm$ and at most $CRDt\sqrt m$ below that range. Take $D$ larger than four times the sum of the absolute constants in the first two bounds, then $R=R(D)$, and finally $N_{\min}/m$ large enough for the last cost to be at most $Dt\sqrt{m'}/4$. The radius condition follows from $3N_{\max}<m'/4$.
\end{proof}

\section{The likelihood ratio across a cut}
Use a large circle partitioned into left and right intervals. All radii and neighborhoods in the argument can be taken much smaller than either interval. In a list of maps delete from each $V_{N_i}$ the windows meeting both sides after enlargement by a margin $d_0\le N_{\min}$ at both ends. Denote deleted windows by $\mathcal D_i$ and the resulting split maps by $T_i^\#$. We have $|\mathcal D_i|\le C N_i$. Throughout this section the old field $x$ is a fixed arbitrary parameter. Constants $C_q$ may depend on $q$ and the cutoff chosen for it.

We compare two outputs at the same observed value. The determinant and Gaussian density terms are the finite-dimensional change-of-variables terms familiar from nonlinear Gaussian transformations, compare Ramer \cite{ramer}. Absolute continuity alone gives no estimate uniform in the circumference or in the frozen data. We obtain that uniformity by subtracting the two log densities before estimating the traces. The leading term below contains the unmodified Gaussian input, which will let us separate disjoint ranges of sites. Figure~\ref{fig:buffer} shows why deletion must include a margin.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
\draw[->](-4.8,0)--(6,0);
\fill[gray!20](-.72,.03) rectangle (.72,1.97);
\draw[dashed](0,-.20)--(0,2.1) node[above] {cut};
\draw[very thick](-4.3,1.57)--(-1,1.57);
\draw[very thick](1.15,1.57)--(5.3,1.57);
\draw[very thick](-3.2,.83)--(-.34,.83);
\draw[densely dotted,very thick](-.34,.83)--(.38,.83);
\node[right] at (.84,.83) {deleted};
\draw[<->](-.72,-.32)--(.72,-.32);
\node[below] at (0,-.35) {$2d_0$};
\node[above] at (-2.62,1.62) {left window};
\node[above] at (3.22,1.62) {right window};

\end{tikzpicture}
\caption{A retained window stays on its own side even after enlargement by $d_0$ sites at each end. The lower window lies on the left, but its dotted extension reaches the right. It must also be deleted. The same rule applies at the second cut of the circle.}\label{fig:buffer}
\end{figure}

\begin{lemma}[Uniform expansion]\label{expand}
Let $\ell$ be the log likelihood of the image of the Gaussian vector under the full list relative to the split list, evaluated at the split output of $g$. The same statement applies to any consecutive sublist with total weight at most one. For sufficiently small $a_i$ depending only on $q$, we have, uniformly in $g,x$,
\[
 \boxed{\quad
 \ell=\sum_i\frac{a_i}{q N_i}
          \sum_{W\in\mathcal D_i} F(P_W,Q_W)+E,\qquad
 |E|\le C_q\sum_i a_i^2 ,
 \quad} \tag{6}
\]
where $F(P,Q)=\partial_Q f(P,Q)-Qf(P,Q)$ is bounded and Lipschitz. In particular the leading terms are evaluated on the \emph{original} Gaussian inputs.
\end{lemma}

\begin{proof}
We first isolate the linear term for one map and then control the effect of changing its input in a composition.

\lead{One map} Write $N=N_i$, $a=a_i$, $U=V_N/q$, $D_g=DU$ (derivatives in $g$ only). The entries of $U,DU,D^2U$ are bounded respectively by $C_q N^{-1/2}, C_q N^{-1}, C_q N^{-3/2}$, by differentiating the window sums. Entries vanish unless the sites are within $N$ of the output site. The maximum absolute row and column sums of $D_g$ are at most $C_q$. Take $a$ small enough that both for $aD_g$ are below $1/2$. Contraction iteration inverts the map. The determinant is positive by continuity in $a$.

The log density relative to a standard Gaussian, pulled back by the map itself, is
\[
 l_i(g)=-a\langle g,U\rangle+\tfrac12 a^2\|U\|_2^2
                 -\log\det(I-aD_g).
\]
Its gradient has supremum norm at most $C_q a/\sqrt N$. For the first term use
\[\langle g,U\rangle=(qN)^{-1}\sum_W Q_W f(P_W,Q_W)\]
and the compact cutoff. For the second, sum the pointwise derivative bounds over at most $2N$ sites. For the last term use $a\,\operatorname{tr}((I-aD_g)^{-1}\partial_u D_g)$ at coordinate $u$. The inverse has row sums in absolute value at most two, and the derivative is supported in a square of side $O(N)$ with entries $O_q(N^{-3/2})$.

At a common input $l_i-l_i^\#$ has first-order term exactly that in (6), since $\operatorname{tr} D_g=(qN)^{-1}\sum_W\partial_Q f$. The squared norms differ by $O_q(1)$ because only $O(N)$ entries of $U$ change. For the determinant expand $-\log\det(I-aD_g)=\sum_{p\ge1} a^p\operatorname{tr}(D_g^p)/p$, obtained by integrating the geometric series for the derivative. For $p\ge2$, telescope the difference of traces. Each of the $p$ terms pairs $D_g-D_g^\#$, of total absolute mass $O_q(N)$, with a product of $p-1$ matrices of maximum entry at most $C_q^{p-1}/N$ by the row bounds. Taking $a$ sufficiently small makes the remaining series $O_q(a^2)$.

\lead{One list} Write $P_i^{\circ}=T_{\rm first}\circ\cdots\circ T_i$ and $B_i=(P_i^{\circ})^{-1}(P_i^{\circ})^\#$, starting at the identity. Since $B_i=T_i^{-1} B_{i-1} T_i^\#$, the uniform displacement in $\ell^1$ is at most
\[
 \sup_w\|B_i w-w\|_1\le C_q\sum_{r\le i} a_r\sqrt{N_r}.
\]
Indeed the inverse has $\ell^1$ Lipschitz constant at most $1+C_q a_i$ by the column bounds, the single deletion costs $C_q a_i\sqrt{N_i}$ in this norm, and $\sum a_i\le1$.

Let $w_i$ be the output of the split maps with larger index, applied to $g$. Then $B_iw_i$ is the input to $T_i$ in the full experiment producing the same final output. Gaussian density ratios and Jacobians telescope, giving
\[
 \ell=\sum_i\big(l_i(B_i w_i)-l_i^\#(w_i)\big).
\]
Replacing $B_iw_i$ by $w_i$ costs at most $C_q a_i\sum_{r\le i}a_r\sqrt{N_r/N_i}$ by the gradient bound. In the leading term at $w_i$, replacing $w_i$ by $g$ costs at most $C_q a_i\sum_{r>i}a_r\sqrt{N_i/N_r}$, by bounded shifts and the Lipschitz bound on $F$. Both costs sum to $O_q(\sum_i a_i^2)$ because $\sqrt{N_i/N_r}=4^{i-r}$ and $2a_i a_r\le a_i^2+a_r^2$. The combined cost is bounded by $C_q\sum_{i,r}a_i a_r4^{-|i-r|}\le(5/3)C_q\sum_i a_i^2$. No derivative with respect to $x$ enters this estimate.
\end{proof}

\section{Pay only for windows that reach the cut}
Number the operations by $s=1,2,\ldots$ globally. Each uses fresh $g$, and all window indices increase globally. Between operations we may add independent bounded symmetric i.i.d. marks and enlarge $m$. Assume (2) before each operation, with parameters $m_s,t_s$. Require
\[
 m_{s+1}\ge16 N_{\max,s},\qquad t_{s+1}\ge t_s/2,\qquad
 N_{\min,s}\ge 16^{s+1}m_s. \tag{7}
\]

\begin{lemma}[Mixing bound]\label{mix}
An added mark uses no spatial radius. The initial signal is bounded i.i.d. symmetric. There are constants $K(q)\ge1$, depending only on the indicated single-operation choices, such that for any finite construction satisfying these requirements
\[
 \phi(k)\le C\left(\sum_{8N_i\ge k} K(q_{s(i)})^2 a_i^2\right)^{1/2}. \tag{8}
\]
Here $s(i)$ denotes the operation using $i$. The constant $C$ is absolute. The cost assigned to an ordinary operation is independent of all earlier marks. More precisely, choose $\alpha(q)>0$ so that Lemma~\ref{expand} holds when $a_i\le\alpha(q)$, and include $1/\alpha(q)$ in the lower bounds on $K(q)$. If the square root in (8) is below one, every retained weight then lies in this range. Otherwise (8) is automatic.
\end{lemma}

The proof of Lemma~\ref{mix} has two parts. We realize both laws as functions of common exposed variables, then control the fluctuation of the log likelihood when only one side of the cut is random. An unconditional second-moment bound would be insufficient for uniform mixing.

\subsection{Which variables to expose}
Work with finite intervals of past through zero and future from $k$ on. Take a circle so large that the original neighborhoods are unwrapped. Put $d_0=\sum_{8N_i<k}N_i<2k/15$ and call these initial maps removed. If all are removed, the two observations are independent. Otherwise $d_0<N_{\min}$ of the retained list by geometric growth. Place a cut between $d_0$ and $d_0+1$ and a second cut far away. Here $d_0<(k/8)\sum_{j\ge0}16^{-j}$, and the two arcs may both be taken longer than ten times the total range plus the lengths of the test intervals.

Expose all raw site marks and initial variables, all Gaussians of fully removed operations, and, for each remaining operation, only its Gaussian output $z$ from the retained maps, before applying $G$. In the first partially retained list any removed maps are outermost and can be applied afterwards. Thus the old signal for each successive operation is reconstructed from previously exposed variables by the same rule in both experiments, using radius at most $d_0$. The original observations are also recovered with that radius. To check this, give a newly exposed coordinate radius zero relative to the exposed array. A removed map at length $N_i$ increases the running maximum by at most $N_i$, since both sums inspect the same window. A mark, a pointwise clipping and an addition take only the maximum of the input radii. A retained list contributes its exposed output directly. Induction gives the claimed bound even if one operation uses both kinds of maps. In fact the past reads only through $d_0$, and the first future query has index at least $k-d_0>d_0$.

In the split experiment delete the indicated windows of every retained map with margin $d_0$ and keep the same reconstruction. The split exposed variables on either side now depend only on the raw inputs on that side. Indeed a retained split window reads old values exclusively where their reconstruction neighborhoods stay on its own side. At a common exposed prefix the old field is identical in both conditional densities. By the chain rule, the log likelihood of the full enlarged law against the split one, evaluated on split raw inputs, is the sum of (6) over operations. In (6) use the reconstructed old signal from the split experiment. This is exactly the original recursion with the designated windows deleted.

More explicitly, write $\nu$ for the standard Gaussian law on the circle and $\mathcal E_{s-1}$ for the preceding exposures, including the raw marks. If $x=x(\mathcal E_{s-1})$, the two conditional laws for the new exposure are
\[
 (T_{s,x})_\#\nu,\qquad (T_{s,x}^{\#})_\#\nu,
\]
where the maps denote the retained compositions and the subscript denotes pushforward. The initial data have the same law. Multiplying these kernel density ratios at the observed coordinates therefore gives the full density ratio on exposures. In particular, if the split exposure map on independent raw halves is $\mathcal B(l,r)$ and the sum of the log ratios there is $\Lambda(l,r)$, every bounded test $a$ satisfies
\[
 \E_{\rm full}a(\mathcal E)
   =\int a(\mathcal B(l,r))\,e^{\Lambda(l,r)}\,d\mu_L(l)\,d\mu_R(r).
\]
The two components of $\mathcal B$ are functions of $l$ and $r$ separately. The reconstructed field at an arbitrary site right at the cut need not have this property. It is the enlarged-window deletion that keeps such sites out of the retained split maps.

\subsection{The old field near a cut}
Freeze the raw left inputs arbitrarily. On the left, replace each old field by the ordinary uncut field made from those left inputs extended on the right by any fixed admissible data. On the right use the ordinary uncut field made from the right inputs extended on the left by independent copies. Use one common extension through all operations, independent of the frozen left inputs. It is harmless to include this auxiliary randomness when computing norms.

At the start of operation $s$ the \emph{sum of absolute changes} on both sides in this replacement is at most
\[
 C\sum_{u<s}t_u\sum_{i:\,s(i)=u}a_i\sqrt{N_i}
 \ \le\ C t_s\sqrt{m_s}. \tag{9}
\]
Here is why large marks never enter. In (5) the base terms agree on their own sides, as do the initial values and every raw mark. Each increment can differ only within $C N_i$ sites of the cuts. For a removed index no preceding map has any deletion. For a retained index all preceding deletions use margin $d_0\le N_i$, and the total radius used through that increment is at most $\sum_{r\le i}N_r<2N_i$. This proves the support assertion by locality. Apply the pointwise bound in (5), which holds in both recursions. The last inequality follows by summing $2^{s-u}4^{-(s-u)}$, since $t_u\le 2^{s-u}t_s$ and $N_{\max,u}\le m_s16^{-(s-u)}$ by (7). No estimate of the sensitivity of an update to a changed mark is involved.

Put $b_i=K(q_{s(i)})a_i$, taking $K$ large enough to absorb the constants in (6), its square-root error coefficient and the Lipschitz and size bounds of $F/q$. Write $H^2=\sum_{8N_i\ge k} b_i^2$. The cost of (9) in term $i$ of (6) is at most $C b_i\sqrt{m_s/N_i}$. Their sum is $O(H)$ by Cauchy--Schwarz, since
\[
 \sum_s\sum_{i:\,s(i)=s} m_s/N_i\le C\sum_s16^{-s}<\infty . \tag{10}
\]
We may also omit from both window sums all \emph{right} sites within distance $2m_s$ of either cut, now at cost $O(H)$ in exponential norm. Indeed the old field on the extended right has its ordinary stationary law. For the omitted subintervals (2) and the bound following (3) give norm $O(t_s\sqrt{m_s})$, and for the fresh Gaussian the corresponding bound is $O(\sqrt{m_s})$. Use the same Lipschitz and summation argument. These assertions are uniform for every frozen left input.

\subsection{The annular estimate}
Let $Y_i$ be the resulting leading term. It is bounded by $C b_i$ and reads only right inputs at distance at most $4N_i$ from the cuts, in addition to fixed left data. Measure distance to the nearest cut at the intervening half-integer. For $l\ge0$ define $Y_{i,l}$ by dropping right sites within distance $2m_s+16^{i-l}$ of the cuts. As soon as $16^{i-l}<m_s$ drop just those within $2m_s$, giving $Y_{i,l}=Y_i$. Set $Y_{i,-1}=0$. With $Z_{i,l}=Y_{i,l}-Y_{i,l-1}$,
\[
 \|Z_{i,l}\|_{\exp}\le C b_i4^{-l}.
\]
For $l=0$ use boundedness. For each nonzero difference with $l\ge1$, the newly admitted intervals have length $O(16^{i-l+1})$ with $16^{i-l+1}\ge m_s$. Apply the interval bounds following (3) and divide by $\sqrt{N_i}$, with $t_s$ also removed for the old signal. Summation over $O(N_i)$ windows is canceled by the factor $1/N_i$.

For fixed $l$, these differences depend on right raw inputs at distances in
\[
                    (16^{i-l},4\cdot16^i] .
\]
The buffer $2m_s$ more than covers the old radius $m_s/4$. In particular no random extension on the left is still read. In the final nonzero difference, where the extra cutoff has just dropped to zero, $16^{i-l}<m_s$, so the stated lower endpoint still holds. The upper endpoint follows from the width of a deleted window, its margin and the old radius. The distance ranges are disjoint for indices $l+2$ apart, even if their windows use the same Gaussian layer. Hence within each residue class modulo $l+2$ the differences are independent. Use (1) after centering in each class, then Cauchy--Schwarz over classes. If $\E_R$ denotes integration in the independent right inputs including extension, this gives
\[
 \left\|\sum_i (Y_i-\E_R Y_i)\right\|_{\exp}
 \le C H\sum_{l\ge0}\sqrt{l+2}\,4^{-l}\le C' H .
 \tag{11}
\]
All sums over $i$ here are restricted to retained indices.

\lead{Back to conditional probabilities} Let $\Lambda$ be the log likelihood on split raw inputs. By (6), (9)--(11),
$\|\Lambda-\E_R\Lambda\|_{\exp}\le C(H+H^2)$ uniformly in the left inputs. For small $H$ put $U=\Lambda-\E_R\Lambda$. The centered expansion used in (1) gives
\[
 \E_R e^{2U}\le1+C H^2,\qquad \E_R e^U\ge1 .
\]
The full law is the image of split raw inputs tilted by $e^\Lambda$ under the split observation map. Given any left input, the tilted right density is $e^U/\E_R e^U$. Its total variation distance to the original right law is at most $C H$ by Cauchy--Schwarz. Indeed its squared density fluctuation has mean $\E_R e^{2U}/(\E_R e^U)^2-1=O(H^2)$. The right output map is independent of the left input. In fact the left mixing measure under the full experiment is
\[
 d\widetilde\mu_L(l)=\left(\int e^{\Lambda(l,r)}\,d\mu_R(r)\right)d\mu_L(l).
\]
For a past event restrict this measure to its inverse image and renormalize. Either way the right law is a mixture of kernels within $CH$ of the same split right law. The two probabilities of a future event therefore differ by at most $2CH$, with no division by the probability of the past event in the error. This proves (8) for small $H$ and the trivial bound suffices otherwise. Enlarge the circle and then approximate general events by cylinders. Reversal gives the same bound in the opposite direction. \hfill\(\square\)

\section{Spending the rate bound}
Suppose $A(\infty)=\infty$. Choose any $\eta>0$. We give successive window indices capacities $u_i$ so that
\[
 \sum_{8\cdot16^i\ge k} u_i^2\le C\eta^2 h(k)^2 . \tag{12}
\]
We will impose $K(q_{s(i)})a_i\le u_i$ and the smallness for (6). Thus (8) gives $\phi(k)\le C'\eta h(k)$.

Take $K_l^*=16^{2^{l+1}}$, $H_l=h(K_l^*)$. For $2^{l-1}<i\le2^l$, $l\ge1$, put
\[
 u_i=\eta\,2^{-l/2}
 \left(\sqrt{H_l^2-H_{l+1}^2}+H_l\1_{\{l\ {\rm selected}\}}\right),
 \qquad u_1=0 .
\]
Select infinitely many $l$ so that $H_l$ decreases by at least a factor two between selections. At the first eligible group $k\le K_l^*$. The basic squares telescope and the extra squares form a geometric tail. This proves (12). At any selected $l$,
\[
 W_l=\sum_{i\le2^l}u_i
 \ge c\eta\sum_{r=1}^l 2^{r/2} H_r
 \ge c'\eta A(K_l^*)-O_h(\eta). \tag{13}
\]
For the first bound use $H_r\le H_l+\sum_{v=r}^{l-1}\sqrt{H_v^2-H_{v+1}^2}$ and sum geometrically. For the second, the sum on $\log_2 K_r^*<j\le\log_2 K_{r+1}^*$ is at most $C2^{r/2}H_r$ by monotonicity. This uses the left endpoint, so jumps of $h$ at the right endpoint cause no loss. Even the basic capacities have divergent sum by the same calculation with the tail to infinity. All capacities tend to zero.

\lead{Why the extra spacing is affordable} After any fixed start, use ordinary operations $q=1/64$, taking capacities greedily until the weights sum to one and reducing the last weight if necessary. Between marks take the smallest new memory $m_{s+1}=16N_{\max,s}$. For operation $s$ skip only $O(1+s)$ indices beyond the preceding maximum to ensure (7) and the other fixed lower bounds on $N_{\min}/m_s$. We may begin far enough out for the weights to meet the smallness in (6). If we complete $p$ further operations before an endpoint, at most $C(p+1)^2+O_{\rm start}(p+1)$ indices were skipped, including any spacing before the next incomplete operation. These lost indices have total capacity $o(p+1)$ as $p\to\infty$ by square summability. Indeed discard a fixed prefix, apply Cauchy--Schwarz with arbitrarily small tail norm, then restore the prefix. This holds for every selection with the prescribed geometric decrease, uniformly on tails by (12). Endpoint rounding costs at most one extra capacity per operation. In particular, with a fixed initial cost $W_{\rm start}$ that includes any preparatory operations,
\[
 W_l\le W_{\rm start}+(p+1)(K(1/64)+1)+o(p+1).
\]
The $+1$ in the number of operations pays for the unfinished list. The tail estimates are uniform in the next selected endpoint, so this inequality also forces $p\to\infty$ as that endpoint recedes. Consequently the number of ordinary halvings by a sufficiently late selected endpoint is at least $c W_l$ for an absolute $c>0$. The finitely many indices before the fixed start can have arbitrarily large but fixed cost. The greedy procedure cannot stall since the basic sum diverges.

We must carry unfinished operations across ordinary group boundaries. For example, for $h(k)=(\log k)^{-1/2}/\log\log k$ at large $k$, the series defining $A$ diverges like a constant times $\sum 1/(j\log j)$. Yet $2^{l/2}H_l=O(1/l)$, so even the entire capacity of group $l$ tends to zero. Starting over in every group would eventually prevent any further reduction.

\section{The observable failure}
Start with independent fair signs at $t=m=1$. Use $j$ for the mark number and $s$ for the global operation number. We choose selected endpoints $l_j$ successively. Put
\[
 A_j^*=A(K_{l_j}^*),\quad e_j=\exp(-c_0\eta A_j^*),\quad
 n_j=16^{2^{l_j}+b},\quad D_j=e_j\sqrt{n_j}
\]
with $16^b\ge16R$ fixed and $c_0>0$ a sufficiently small absolute constant. Then $n_j$ is at least $Rm$ for the last memory before the mark. By (13) and the halving count, the terminal $t$ just before mark $j$ is at most $e_j^2$. We can finish any finite preparatory operations specified after the preceding mark using the basic capacities before the new selected group begins. Carry incomplete operations across every unselected group boundary. Discard an unfinished operation only at a selected mark endpoint. After each mark discard indices through $\log_{16} n_j$. These are finite costs fixed before the next selection.

At mark $j$ add an independent i.i.d. sequence $J_j$ of symmetric signs with magnitudes $D_j/\sqrt{\lambda_j}$ on an event of probability $\lambda_j/n_j$, zero otherwise. Alternate $\lambda_j=1,2$. Reset $m=n_j$, $t=2e_j$. The seminorm is at most $e_j+e_j^2$. For intervals of length at most $n_j$, the number of hits has exponential norm bounded absolutely by the binomial generating function. Their contribution is thus at most $C e_j\sqrt{n_j}$ in that norm. The old field costs at most $C_0 e_j^2\sqrt{n_j}$ by (3) for lengths at least $Rm_{\rm old}$ and at most $CRD e_j^2\sqrt{m_{\rm old}}$ otherwise. Choose $D$ large initially and the endpoint sufficiently late. This proves (2) and preserves (7). For the first $j$ operations following this mark take $q=1/(64j^2)$, then restore the ordinary value. Each such finite preparatory list is possible even when its $K(q)$ is large.

For $R_*<\infty$ select from an unbounded set with
$\log L(K_l^*)\le c_0\eta A(K_l^*)$. This works whenever $c_0\eta>2R_*$ by rounding $x$ down to $K_l^*$ and using $A(K_{l+1}^*)\le2A(K_l^*)$. Take the endpoints so late that $e_{j+1}\le2^{-j}e_j$ and $D_j>2\sum_{r<j} D_r$. This is possible since $A(x)=O_h(\sqrt{\log x})$. In particular $D_j\to\infty$.

\lead{The marginal} All the base terms $qtG(g)$ in (5) and all correction increments are absolutely summable with deterministic bounds, since $t$ halves between resets and $\sum e_j<\infty$. The marks converge absolutely in one-site $L^2$ by the triangle inequality. The limit is stationary, centered and reversible. The mixing inequality passes to it by first integrating level sets of continuous finite-coordinate tests in $[0,1]$, then taking limits and approximating indicators by regularity and general events by cylinders. By starting sufficiently far out we also impose $\phi(1)<1/4$ by the square tail in (12).

There are only finitely many hits at a site almost surely by summability of $\lambda_j/n_j$. If the last hit has large index $j$, then $|X_0|\le3D_j\le K_{l_j}^*$. The expectation of $X_0^2L(|X_0|)$ is bounded by a finite constant plus
\[
 18\sum_j e_j^2 L(K_{l_j}^*)\le18\sum_j e_j<\infty.
\]

\lead{The sums} At time $n_j$ the old sum divided by $\sqrt{n_j}$ costs $O(e_j^2)$ in $L^2$ by (3). All later marks together cost at most $\sum_{r>j}e_r=o(e_j)$ in these units. The fresh base terms in (5) are centered i.i.d. within each operation. The sum of their standard deviations over all operations after mark $j$ is at most
\[
 C\sum_{r\ge j} e_r (r^{-2}+2^{-r})=o(e_j).
\]
Finally (5) bounds the later correction cost in these units by
\[
 C e_j\sum_{i\ {\rm after}\ j} a_i\sqrt{n_j/N_i}=o(e_j)
\]
by geometric growth, $N_i>n_j$ and $\sup_{i\ {\rm after}\ j}a_i\to0$. Hence
\[
 \frac{\|S_{n_j}-A_{n_j}(J_j)\|_2}{D_j}\to0,\qquad
 \frac{\sigma_{n_j}}{D_j}\to1 .
\]
By the binomial formula, the limits at odd and even endpoints are
$\lambda^{-1/2}\sum_{r=1}^{P_\lambda}\xi_r$ for $\lambda=1,2$, with a Poisson count of mean $\lambda$ and independent fair signs. These laws have variance one and fourth moments $3+1/\lambda$ by conditioning on the count. No nonconstant affine images can agree. Indeed a nondegenerate affine limit along all times would be an affine image of each law. Tightness bounds slopes by testing two separated intervals of positive limiting mass, then bounds translations. Subsequence extraction gives a nonzero limiting slope for a nondegenerate limit.

For completeness, $b_n=\E|S_n|$ diverges at the selected times by convergence of first absolute moments. For $n>m$, write $S_n=U+V$ with $V$ the last $m$ terms. Test with $\operatorname{sign} V$. By centering and the event definition,
\[
 b_n\ge b_m-2\phi(1)\E|U|\ge b_m-2\phi(1)(b_n+b_m).
\]
Thus $b_n$ and $\sigma_n$ diverge along all times. Taking $\eta=d/C'$ in the rate comparison proves the theorem. \hfill\(\square\)

\section{A slowly varying truncated second moment}
The same construction explains why reversibility does not restore the absolute-moment conclusion of Peligrad's Conjecture~1.3 \cite{pe90}. Her Theorem~2.1 assumes regular variation of the tail with exponent $-2$. A slowly varying truncated moment allows much sparser tail mass. See also the distinction between the marginal domain of attraction and attraction for all uniformly mixing sequences in \cite[pp.~6--7]{gr20}. Here are the modifications for a divergent $A$ and any positive rate multiplier.

Keep $\lambda_j=1,2$ alternately, take $e_j=1$, $D_j=\sqrt{n_j}$, and require the old parameter immediately before each mark to be at most $2^{-j}$. This is possible by the divergent basic capacities after every fixed start. Reset to $t=2$ at the mark. The proof of (2) at the reset uses only the binomial exponential bound and the small old parameter and is unchanged. Require $n_{j+1}\ge n_j^4$. The estimates of the fresh noises and subsequent corrections at $n_j$ remain $o(1)$ in units $\sqrt{n_j}$ because $\sum_{r\ge j}(r^{-2}+2^{-r})\to0$. In detail, the noise in epoch $r$ contributes at most $C(r^{-2}+2^{-r})$ by summing $qt$ first over the $r$ preparatory halvings and then over the remainder. For the corrections use $t\le2$ and sum over all later windows at once. The bound is
\[
 C\sup_{i\ {\rm after}\ j}a_i\sum_{16^i>n_j}\sqrt{n_j/16^i}=o(1).
\]
Thus the estimate for corrections does not require summability of the reset heights. Subsequent marks cost at most $\sqrt2\sum_{r>j}\sqrt{n_j/n_r}=o(1)$ in $L^1$. Thus the same two limits hold with convergence of first absolute moments. We again have $b_n\to\infty$, $\phi(1)<1/4$ and no affine limit.

For completeness write $X_0=J+R$ for the sum of the raw marks and the other terms. The latter series converges in $L^2$ by the noise estimate and the geometric window lengths. The marks converge absolutely in $L^1$. Their independent signs give infinite second moment by conditioning on all activations. Indeed the conditional second moment is the sum of the squared active amplitudes, whose expectation is $\sum_j1$. Since $R$ is square integrable, cancellation cannot make $J+R$ square integrable. For $x\ge1$, the sum of the hit probabilities for amplitudes above $x$ is $O(x^{-2})$. The sum of smaller marks has fourth moment bounded by $C(\sum_{n_j\le2x^2} n_j+\#\{j:n_j\le2x^2\}^2)=O(x^2)$ by independence and symmetry. Hence $\PP(|J|>x)=O(x^{-2})$, and the same holds for $X_0$. Its truncated variance tends to infinity with bounded increments on every fixed multiplicative interval. It is therefore slowly varying. Stationarity, mixing and reflection symmetry pass to the limit as before.

\end{document}